\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,needspace}
\usepackage[textwidth=150mm,textheight=230mm,headsep=17pt,footskip=28pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{26,64,96}
\usepackage[bookmarksdepth=2,colorlinks,allcolors=link,pdftitle={Quantum cohomology and the irrationality of smooth hypersurfaces}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{main}{Theorem}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\prim}{\mathrm{prim}}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\grad}{grad}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frac}{Frac}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title[Irrationality of smooth hypersurfaces]{Quantum cohomology and the irrationality\\ of smooth hypersurfaces}
\author{David Fernandez-Caballero}
\date{3 January 2027}

\begin{document}
\begin{abstract}
We prove that every smooth complex hypersurface of degree $d\geq 4$
and dimension $1\leq n\leq 2d-2$ is irrational.
We give a necessary condition for rationality of a smooth projective
variety of dimension at least four in terms of Hodge multiplicities
and solutions of the quantum differential equation at a single
eigenvalue. For hypersurfaces of Fano index at least two we apply
this condition at the eigenvalue of quantum multiplication by the
Euler field on $H^{n-1,1}$. The obstruction comes from the point
class and a curve class on a smooth model of a blowup center.
\end{abstract}
\maketitle

\section{Introduction}

Which smooth complex hypersurfaces of degree $d$ and dimension
$n\geq1$ are rational?

Hyperplanes and smooth quadrics are rational.

It is conjectured that every smooth cubic of odd dimension is
irrational and that in even dimension $n\geq4$ a very general
cubic is irrational. A smooth plane cubic has genus one, and
Clemens and Griffiths \cite[Theorem~13.12]{CG} proved that every
smooth cubic threefold is irrational. In higher odd dimensions no
smooth rational cubic is known. Every smooth cubic surface is
rational, and smooth rational cubics exist in every higher even
dimension. Katzarkov, Kontsevich, Pantev and Yu
\cite[Theorem~6.8]{KKPY} recently proved that a very general cubic
fourfold is irrational. The problem of characterizing the rational
members remains open even in dimension four.

In degree at least four, no smooth rational hypersurface of positive
dimension is known. It is natural to ask whether every such
hypersurface is irrational. We prove the following

\begin{main}
\pdfbookmark[2]{Main theorem}{theorem.main}
Let $X\subset\PP^{n+1}_{\C}$ be a smooth hypersurface of degree
$d\geq4$. If $1\leq n\leq 2d-2$, then $X$ is irrational.
\end{main}

Hotchkiss \cite[Theorem~1.1]{Hot} for $d\geq5$ and B\"ohning,
Graf von Bothmer, Pirutka and Zhang \cite[Theorem~1.1]{BGPZ} for
$d=4$ have proved that a very general hypersurface of degree
$d\geq4$ in any positive dimension admits no integral decomposition
of the diagonal and is therefore stably irrational. Our theorem
establishes ordinary irrationality for \emph{every} smooth
hypersurface in the stated range, including special members with
additional Hodge classes.

For fixed $n$, irrationality of every smooth member was already
known for $d\geq n+1$, with $d\geq4$. Indeed, if $d\geq n+2$,
adjunction gives a nonzero top form, which excludes rationality
by birational invariance. For $d=n+1$ the result follows from
birational superrigidity, by de Fernex
\cite[Theorem~A and erratum]{dF}, with de Fernex, Ein and
Musta\c{t}\u{a} \cite[Theorem~4.1]{dFEM} for $4\leq d\leq6$.

Our theorem lowers the degree bound to $(n+2)/2$, still subject
to $d\geq4$. We write $h=c_1(\OO_X(1))$ and $\iota=n+2-d$, so that
$-K_X=\iota h$. In terms of the degree and the Fano index the
range to be considered is
\begin{equation}\label{range}
          \frac{n+2}{2}\leq d\leq n
          \qquad\text{or equivalently}\qquad
          2\leq\iota\leq d .
\end{equation}
Two recent preprints establish irrationality for all smooth members
in the first two quartic cases of \eqref{range}. Cai, Harder and Lee
\cite[Table~2, no.~15, and Theorem~4.15]{CHL} treat quartic fourfolds
and Brockhof, Galindo, Katzarkov and Muniz Martins
\cite[Theorems~C and 5.8]{BGKM} treat quartic fivefolds.
For quartic sixfolds Ottem \cite[Theorem~1.1]{Ott} proved stable
irrationality of the very general member.

For arbitrary smooth members the question remains open in degrees
$4\leq d<(n+2)/2$, or equivalently in dimensions $n\geq2d-1$,
beginning with quartic sevenfolds. The boundary has a Hodge-theoretic
meaning. For $d\geq4$ and Fano index at least two we have
$h^{n-1,1}(X)=h^0(X,\OO_X(d-\iota))$ by \eqref{hodge}. This
number is positive precisely in the range \eqref{range} and equals
one only at its boundary $\iota=d$.

The idea of the proof is to refine the restrictions that Hodge
theory imposes on the centers of blowups in a weak factorization
of a hypothetical birational map $X\dashrightarrow\PP^n$. In the
range \eqref{range}, the nonvanishing of $H^{n-1,1}(X)$ forces
the occurrence of centers of dimension $n-2$ admitting holomorphic
top forms. Ordinary cohomology, however, allows the multiplicity
$h^{n-1,1}(X)$ to be distributed among several centers.

Quantum cohomology gives a finer picture. We build on the birational
method of Katzarkov, Kontsevich, Pantev and Yu
\cite[\S5.2.4 and Proposition~5.30]{KKPY} and on the use of the
quantum connection in birational geometry by Carazolli, Cavenaghi,
Katzarkov, Kontsevich and Muniz Martins \cite[\S4]{CCKKM}.
On $X$ the whole of $H^{n-1,1}(X)$ belongs to a single eigenspace
of quantum multiplication by the Euler field. By following the Hodge
multiplicity together with the differential equation at this eigenvalue,
we show that a single blowup center $W$ must have geometric genus
$h^{n-1,1}(X)$. The geometry of $W$ in turn constrains the solutions
of the quantum differential equation at the corresponding eigenvalue.
The class of a point and, when necessary, a suitably chosen curve
class on a smooth birational model of $W$ impose conditions that
the hypersurface cannot satisfy.

\subsection*{Hodge theory and blowup centers}
The blowup formula expresses the contribution of the center as a
sum of Tate twists, each of which preserves the difference $p-q$.
For $H^{n-1,1}(X)$ this difference is $m=n-2$. Every nontrivial
blowup in the factorization has center of dimension at most $m$,
so the only possible contribution of difference $m$ comes from
$H^{m,0}$ of a center of dimension $m$.

For a blowup along a center of codimension $c$, Iritani's formal
decomposition theorem \cite{Iri} splits the quantum connection
into the connection of the original variety and $c-1$ copies of
the connection of the center. The splitting respects Hodge
differences \cite{IriH}. We shall see that at generic formal
parameters the spectra of Euler multiplication on these summands
are disjoint. Thus the multiplicity at our eigenvalue passes
intact to a single summand. Since $\PP^n$ has no Hodge summand
of difference $m$, this multiplicity must eventually occur on
$H^{m,0}(W)$ for some center $W$.

The point class and the holomorphic top forms belong to the same
eigenspace. Cavenaghi, Katzarkov and Kontsevich made this observation
for threefolds \cite[Lemma~5.4]{Lect}. Indeed, since $p_g(W)>0$,
rational curves do not cover $W$. Every holomorphic top form and
the class of a point therefore have classical products with all classes. For parameters of type $(p,p)$,
quantum multiplication by the Euler field acts on both by the
unit coordinate. Thus all the top forms occur at the eigenvalue
we have followed, giving
\[
                        p_g(W)=h^{n-1,1}(X).
\]

\subsection*{The point and the curve}
What does the point on $W$ force on $X$? For each variety $Y$ we
write $U$ for quantum multiplication by the Euler field and let
$\mu$ act on $H^k(Y)$ by $(k-\dim Y)/2$. At an eigenvalue
$\lambda$ we use the equation
\begin{equation}\label{normalized}
       u\frac{dy}{du}+\left(\mu-\frac m2\right)y
                  =\frac{U-\lambda}{u}\,y .
\end{equation}
We consider solutions with values in $\bigoplus_p H^{p,p}(Y)$.
The shift by $m/2$ stays the same throughout the factorization.
On $W$ it makes $y=[\mathrm{pt}]$ a constant solution at the
unit coordinate, since $\mu[\mathrm{pt}]=(m/2)[\mathrm{pt}]$.

As in \cite[\S9.4]{Lect}, we measure orders of growth in the
cohomology lattice at $u=0$. The comparison under blowups preserves
this lattice. Thus on $X$, at the eigenvalue carrying
$H^{n-1,1}(X)$, equation \eqref{normalized} must have a power
series solution of order zero.

We first consider the ambient cohomology of $X$, the span of the
powers of $h$, and take the parameters in this same span. The
ambient summand at the eigenvalue in question has rank $d-1$.
On it \eqref{normalized} has $d-1$ independent formal solutions
in fractional powers of $u$, of orders
\begin{equation}\label{introorders}
                 \frac{\iota k}{d}-1,\qquad 1\leq k\leq d-1 .
\end{equation}
For a quintic fivefold these are $-3/5,-1/5,1/5,3/5$. All classes
of type $(p,p)$ are ambient. Since the orders are distinct, every
nonzero solution has one of these four orders. The point alone
gives a contradiction. More generally it suffices when $\iota\nmid d$,
once we understand the effect of the primitive parameters in even
dimension.

For a quartic sixfold the ambient orders are $0,1,2$. Even a
second solution of order one, such as a curve might supply on a
fourfold, would be consistent with this list. Here we use a further
consequence of the comparison. An invertible power series change
of frame acts on all leading coefficients by the same invertible
constant matrix. We can therefore ask whether the leading
coefficients in orders zero and one are linearly independent.

To obtain a second constraint we need a nonzero curve class $C$
on $W$ for which multiplication is classical. We may replace $W$
by a smooth projective birational model, since centers in a
factorization between two such models have dimension less than $m$.
On a suitable model we choose a rational linear combination of
curves having intersection zero with each fixed divisor of a
pluricanonical system. A degeneration argument with a distinguished
insertion shows that these conditions suffice. Writing $a$ for
the unit coordinate, we obtain
\[
       (U-a)[\mathrm{pt}]=0,\qquad (U-a)C=-(K_W\cdot C)[\mathrm{pt}] .
\]
If $\kappa(W)>0$ we can arrange $K_W\cdot C\ne0$. A second
independent solution in the plane spanned by $[\mathrm{pt}]$ and
$uC$ would then require a logarithm. On $X$, however, we shall
find a full set of Laurent solutions after finite ramification
on the diagonal summand at the chosen eigenvalue. By comparison
the same holds on $W$, hence also on this plane. We conclude that
$K_W\cdot C=0$ and $\kappa(W)=0$. Thus $p_g(W)=1$, which forces
$n=2d-2$.

Now $[\mathrm{pt}]$ and $uC$ are solutions with independent leading
coefficients, in different cohomological degrees. Yet on a quartic
sixfold, and indeed on every hypersurface at the boundary $n=2d-2$,
we shall find that the leading coefficients in orders zero and one
lie on a single line. This gives the contradiction.

To make these calculations on $X$ we must allow all parameters
of type $(p,p)$ on the given hypersurface. In even dimension
these may include primitive directions. We construct the deformation
of the quantum connection in these directions from one solution
of the ambient equation.
To identify it with quantum cohomology we use the equations of
Hu \cite{Hu}. One equation leaves a possible constant of integration
at each order. If two potentials first differ in such a constant
by $c$, a second equation forces $c^2=0$.

\subsection*{The proof}
The point and the curve give a necessary condition for rationality
of any smooth projective variety of dimension at least four
(\hyperref[necessary]{Theorem~\ref*{criterion}}). The
\hyperref[mainproof]{proof of the main theorem} in
Section~\ref{ambient} compares this condition with
Proposition~\ref{source}, which describes the solutions at the
eigenvalue carrying $H^{n-1,1}(X)$. The two main difficulties
in this comparison are treated separately. On the hypersurface,
Sections~\ref{deformation} and~\ref{uniqueness} complete the proof
of Proposition~\ref{source} in even dimension by identifying the
primitive deformation. On the center, Sections~\ref{canonical}
and~\ref{vanishing} supply the curve and prove the vanishing
needed in Theorem~\ref{criterion}.

\medskip
\noindent\textbf{Use of AI:} The proof and the text of this
manuscript were generated primarily by GPT-6.2 and GPT-6.3 Astra.

\section{Blowups and an obstruction to rationality}\label{comparison}

The point and the curve on a blowup center give information about
solutions of orders zero and one. To use it on a birational model
we need to recognize the summand of the quantum connection on
which these solutions occur. The Hodge multiplicities will single
out the relevant eigenvalue, and the cohomology lattice will allow
us to compare the solutions there.

Throughout this section $Y$ denotes a connected smooth complex
projective variety. We take cohomology over $\C$ unless a coefficient
group is indicated.
A Tate twist leaves $p-q$ unchanged, so it is natural to keep
track of this difference by means of the Hodge circle, acting on
$H^{p,q}(Y)$ by the character $z^{p-q}$.
We take the parameter $\tau$ of the big quantum product in its
fixed space $\bigoplus_p H^{p,p}(Y)$, retaining the whole
cohomology as fiber. The complex span of the rational Hodge
classes can be strictly smaller than this parameter space. The evaluation
pushforwards of the virtual classes are algebraic, so contraction
with diagonal insertions and the inverse Poincar\'e pairing respects
this action. In particular multiplication by a diagonal class preserves
each sum of Hodge spaces of given difference $p-q$.

In flat cohomology coordinates we write
\[
 C_x y=x\star_\tau y,\qquad
 E=c_1(T_Y)+\sum_p(1-p)\tau^{p,p},\qquad U=C_E .
\]
Here $\tau^{p,p}$ denotes the component of $\tau$ of the indicated
type. The genus-zero primary product is given by
\[
 (C_xy,z)=\sum_{\beta}\sum_{l\geq0}\frac{Q^\beta}{l!}
        \langle x,y,z,\underbrace{\tau,\ldots,\tau}_{l}\rangle_{0,\beta}^{Y}
\]
with $\beta$ ranging over effective classes and $(\, ,\,)$ the
Poincar\'e pairing. We use the algebraic virtual class and the usual
genus-zero axioms \cite{Behrend,BF}. Our convention for the flat
quantum connection is
\begin{equation}\label{conn}
 \nabla_x=\partial_x+C_x/u,\qquad
 \nabla_{\partial_u}=\partial_u-U/u^2+\mu/u,\qquad
 \mu|_{H^k(Y)}=\frac{k-\dim Y}{2}\,\id .
\end{equation}
For constant even directions the identities we will use are
\begin{equation}\label{flat}
 \partial_x C_z=\partial_z C_x,\qquad
 [C_x,C_z]=[C_x,U]=0,\qquad
 \partial_x U=C_x+[C_x,\mu] .
\end{equation}
They follow from the potential, associativity and homogeneity.
Indeed the divisor and dimension equations give
$\mathcal L_E(\star)=\star$, and
$\partial E=(1-\dim Y/2)\id-\mu$. On the full even parameter
space the same formulas hold with $\tau^{p,p}$ replaced in $E$
by the component of degree $2p$.

\subsection{Hodge multiplicities and leading coefficients}\label{data}
We first work over an algebraically closed coefficient field,
which we shall specify below.
For each distinct eigenvalue $\lambda$ of $U$ we record its multiplicity
on each Hodge difference $k$, that is, the dimension of the
generalized $\lambda$-eigenspace in
$\bigoplus_{p-q=k}H^{p,q}(Y)$. At the same $\lambda$ we study
the differential equation on the summand of difference zero.

Removing the scalar exponential $\exp(-\lambda/u)$ from a horizontal
section of \eqref{conn} in the $u$ direction and multiplying the
result by $u^{m/2}$ gives \eqref{normalized}. Throughout a comparison
we keep the shift $m/2$ and a positive integer $N$ fixed. We record the
dimension over the constants of the space of Laurent solutions in
$u^{1/N}$. For the point and the curve we consider separately
solutions in \emph{integral} powers of $u$. We set
\[
 L_i=\{v:\ \text{there is a solution of \eqref{normalized} of the form }
              u^i(v+uv_1+u^2v_2+\cdots)\}.
\]
Here orders refer to the cohomology frame, with $\ord u=1$.
Both $L_0$ and $L_1$ are subspaces of the same diagonal cohomology
$\bigoplus_p H^{p,p}(Y)$. We record
\[
                   \dim L_0,\qquad \dim L_1,\qquad \dim(L_0+L_1).
\]
For instance, if both spaces are lines, the last dimension tells
us whether they coincide.

A change of frame invertible at $u=0$ acts on all $L_i$ by its
constant term. We may therefore use such changes to split the
connection according to the generalized eigenspaces of $U$. In
fact, after splitting the constant space, we successively remove the
off-diagonal terms of order $u^{j-2}$ in \eqref{conn} by $1+u^j B$,
$j\geq1$. The equation for $B$ between distinct eigenvalues is a
Sylvester equation with invertible operator, a nonzero scalar plus
a nilpotent. The derivative contributes only at the next order.
The changes converge formally.

Every projection of a Laurent solution of \eqref{normalized} to
another block vanishes, as one sees from its first coefficient.
This holds also after ramification. Thus the number of Laurent
solutions independent over the constants is bounded by the rank
of the formal differential summand at $\lambda$, namely the
multiplicity of $\lambda$ on $\bigoplus_p H^{p,p}(Y)$. We say
that the equation at $\lambda$ has a \emph{full set of solutions}
over the indicated Laurent field when this bound is attained.

We must compute these data at generic formal parameters. Upon
specialization, eigenvalues could coalesce and the spaces of
solutions could change. Since the equation and the Hodge
multiplicities depend on the parameters only through the entries
of $U$, it suffices to embed the fields generated by these entries
in a common field. This avoids requiring a common analytic domain
for the quantum connections. The difficulty is that distinct curve
classes on a center can have the same pushforward. We shall use
independent divisor parameters on the center to distinguish them.
Gu\'er\'e \cite[\S\S2--3]{Guere} gives a related formal comparison.

We use effective numerical curve classes, completing in ample
degree and degree in the additive variables. There are finitely many
classes of bounded degree, as one sees by pairing with $aH\pm D_i$
for $H$ ample, a basis of divisor classes $D_i$ and large $a$. The
completed ring is a domain by ordering terms first by total degree
and breaking ties by a translation-invariant order on the lattice
of exponents. Passing from integral homology to numerical classes
just groups torsion. Indeed in dimension $b\geq2$, hard Lefschetz
writes the dual of a rational linear combination of curves as
$H^{b-2}\xi$ with $\xi$ a rational $(1,1)$ class. Lefschetz $(1,1)$
and the Hodge index theorem give nondegeneracy of the pairing with
divisors. In lower dimension the assertion is immediate. The
grouping is a ring homomorphism, so it preserves matrix products
and inverse identities.

In the fraction field of this ring we denote by $F_Y$ the subfield
generated over $\C$ by the entries of $U$ in a constant basis
adapted to the Hodge decomposition. Our field of constants is
$\overline F_Y$.

To pass to a common field in the blowup formula we use the fact
that all the dimensions above are unchanged by extension of
constants. We give the argument for the differential equation,
where one has to allow all the coefficients of a Laurent series
to lie in the larger field.

For a differential system over $F((t))$, solutions independent
over the constants $F$ are independent over $F((t))$. Indeed, if
we normalize one coefficient in a shortest dependence to one,
differentiation gives a shorter dependence unless all coefficients
are constant. The solution space is therefore finite-dimensional,
so finitely many scalar Laurent coefficients give coordinates on it.
For a field extension $F'/F$, any solution over $F'((t))$ agrees in
these positions with a unique $F'$-linear combination of an $F$-basis
of the original solution space. If the difference has a nonzero
coefficient, an $F$-linear functional $F'\to F$ detecting it gives,
coefficient by coefficient, a nonzero solution over $F((t))$ vanishing
at all the chosen positions, a contradiction.
This operation commutes with the equation since each coefficient
of a product is a finite sum. The order filtration and its coefficient
images commute with extension too, being kernels and images of
finite matrices on a finite basis with a common lower bound on
orders. This argument applies both to $t=u$ and to $t=u^{1/N}$.

\subsection{Comparison under a blowup}
\begin{proposition}\label{blowup}
Let $\widetilde Y$ be the blowup of $Y$ along a smooth connected
center $Z$ of codimension $c\geq2$. To each distinct eigenvalue we
associate its Hodge multiplicities, the dimension of the
space of Laurent solutions in $u^{1/N}$ and the dimensions of
$L_0$, $L_1$ and $L_0+L_1$ as in Section~\ref{data}. The resulting
multiset for $\widetilde Y$ is the disjoint union of the multiset for $Y$ and $c-1$ copies
of that for $Z$.
\end{proposition}

The value of $\lambda$ itself plays no part in this assertion.
In particular we may use a different comparison field at each
step of a weak factorization.

\begin{proof}
Iritani's decomposition theorem supplies the formal isomorphism
of quantum connections. We must check that the connections it
compares are still generic for the individual varieties and that
the spectra of the different summands are disjoint.

The first issue arises already when $Y=\PP^4$ and $Z$ is a
smooth quadric surface in a hyperplane. Its two rulings have the
same pushforward and the same degree against $c_1(N_{Z/Y})$.
The Novikov substitution for the center therefore identifies
all $l+1$ bidegrees of total degree $l$. Yet if we retain a divisor
parameter $x$ along one ruling, the divisor equation distinguishes
these bidegrees by the factors
\[
                        1,e^x,\ldots,e^{lx}.
\]
In general the divisor parameters will separate the curve classes
in just this way, while the unit parameters will separate the
spectra. We first explain why these parameters can be varied
independently in the decomposition.

We write $\pi:\widetilde Y\to Y$ for the blowup, $i:Z\hookrightarrow Y$
for the inclusion and $B$ for the exceptional divisor. We set
$\rho=c_1(N_{Z/Y})$ and denote by $q$ the Novikov monomial of a
line in an exceptional fiber. Grouping
torsion commutes with the Novikov substitutions below. Indeed
$\pi_*$ and $i_*$ take torsion to torsion, and the pairings with
$B$ and $\rho$ kill torsion. We use
\cite[\S\S2.2--2.3, 5.5.1, Theorem~5.18 and (5.38)--(5.47)]{Iri}
together with \cite[\S2, Proposition~8 and Lemma~10]{IriH}.
With $p=q^{-1/s}$, where $s=c-1$ for $c$ even and $s=2(c-1)$ for
$c$ odd, we can make the comparison over
\[
               \mathcal R=\C((p))[[Q,\widetilde\tau]]
\]
where $Q$ denotes the Novikov variables of $Y$ and
$\widetilde\tau$ the diagonal parameters of $\widetilde Y$.

The connection of $\widetilde Y$ is isomorphic to the direct sum of
the pulled-back connections of $Y$ and $c-1$ copies of $Z$. The
isomorphism and its inverse are defined over $\mathcal R[[u]]$.
Indeed we read Iritani's graded $\C[u]((p))$ coefficient by
coefficient in $u$. In each homogeneous component the exponent
of $p$ is determined once the other powers and the matrix entry are
fixed. There is no need for a lower bound on that exponent uniform
in the power of $u$. The intertwining includes the $u$-connection
of \eqref{conn}, with each summand using its own dimension in $\mu$.
In particular the degree shift of the center map introduces no
extra scalar residue.

We need the comparison on the whole cohomology even though
our parameters have type $(p,p)$. For instance, on a quintic
fivefold the multiplicity we wish to follow is in odd degree.
The quantum differential modules of
\cite[\S2.3]{Iri} have fiber $H^*$, with odd parameters in an
exterior algebra. The coordinate map and the isomorphism on fibers
are equivariant for the Hodge group, acting trivially on $u$ and
the Novikov variables \cite[Proposition~8]{IriH}. We use just the
Hodge circle in this assertion. Its element $-1$ acts by
$(-1)^{p-q}=(-1)^{p+q}$. The coordinate map and its inverse take
the circle fixed subspaces to one another. Base change to these
subspaces sets all odd variables to zero and retains both parities
of the fiber. The isomorphism respects each Hodge difference there,
since Tate twists are trivial on the circle. We restrict the fiber
to difference zero only for the differential equation.

After subtracting their values at $Q=\widetilde\tau=0$, the additive
parameters of \emph{all} the summands are independent coordinates
over $\C((p))[[Q]]$. This follows from the invertible Jacobian
in Theorem~5.18 and the formal inverse in (5.47), also on taking
circle fixed points. The constant shift on $Y$ starts with
$q^{-1}[Z]$. On center copy $j$, $0\leq j\leq c-2$, its unit and
divisor terms are
\[
 -(c-1)e^{-2\pi\sqrt{-1}(j+c/2)/(c-1)}q^{1/(c-1)}\,1_Z,
 \qquad h_j=\frac{2\pi\sqrt{-1}(j+1/2)}{c-1}\rho .
\]
All higher cohomology shifts have strictly positive $p$-order,
since the maps have degree two and $\deg q=2(c-1)$.

We can now check genericity. For each of the varieties in the
comparison it suffices to show that substitution is well defined
and injective on the algebra generated by the entries of $U$.
We write $\tau=a\,1+b+v$, where $b$ has degree two and $v$ has degree
at least four. By the unit and divisor equations,
\begin{equation}\label{entries}
           U=a\,\id+\sum_{\beta} Q^\beta e^{\int_\beta b}M_\beta(v).
\end{equation}
In any polynomial in the entries the coefficient of a given degree
is still a single such exponential times a series in $v$ polynomial
in $a$.

On the blowup the substitution is
$\widetilde Q^\gamma\mapsto Q^{\pi_*\gamma}q^{-B\cdot\gamma}$.
For fixed additive monomial and fixed pushed-forward degree there
is at most one exceptional power in each entry. Indeed for homogeneous
input $x$, output $z$ and parameter insertions $\tau_i$, the
dimension equation gives
\[
 \begin{aligned}
 c_1(T_{\widetilde Y})\cdot\gamma
    &=1+\frac{\deg x-\deg z}{2}
                   +\sum_i\left(\frac{\deg\tau_i}{2}-1\right)\\
    &=c_1(T_Y)\cdot\pi_*\gamma-(c-1)B\cdot\gamma .
 \end{aligned}
\]
A parameter entering through $E$ has the same net weight.
For a polynomial in the entries there are only finitely many
splittings of the monomial and the projected degree. Thus we get
Laurent polynomials in $q$, and the substitution is injective since
$\pi_*\gamma$ and $B\cdot\gamma$ determine $\gamma$ numerically.
Indeed divisors on the blowup are generated by pullbacks and $B$.
This argument avoids substituting an arbitrary power series in $q$
into a field completed at $q^{-1}=0$.

On the center we must instead separate the contributions to a
given projected degree. For copy $j$ the substitution, including
its constant divisor shift, is
\begin{equation}\label{centermap}
       Q_Z^\beta\longmapsto
       Q^{i_*\beta}q^{-\rho\cdot\beta/(c-1)}e^{\int_\beta h_j}.
\end{equation}
For a fixed projected degree only finitely many $\beta$ occur, since
$i^*H$ is ample. Before the higher shifts, coefficients of all
powers of $v$ have a common lower bound on their $p$-orders by
\eqref{centermap}. The Laurent shift in the unit variable preserves
such a bound by polynomiality. Translation in $v$ by a vector of
positive $p$-order is now well defined and reversible. For each
output monomial the contributions of original degree $l$ in $v$
have order at least $l-O(1)$, also in the double translation, so the
binomial identities for inversion hold modulo every power of $p$.

If a polynomial relation holds after substitution, we translate back.
For each projected degree we obtain a linear relation among the
exponentials $e^{\int_\beta b}$ with coefficients independent of $b$.
The divisor parameters of this copy vary freely, so we can restrict
to a line on which the slopes are distinct. Differentiation at zero
gives a Vandermonde matrix, so every coefficient vanishes. The same argument for
$Y$ is simpler, since its Novikov variables are unchanged and
its shift has positive $p$-order.

We have thus embedded each field separately into
$\overline{\Frac(\mathcal R)}$. These embeddings extend to the
algebraic closures. By \eqref{entries} the unit coordinates translate the
spectra of the summands independently, so two different summands
cannot share a root. Indeed the resultant is monic up to sign in
the difference of the unit coordinates. At $u=0$ the comparison
conjugates the Euler endomorphisms equivariantly. Each root of the
blowup therefore belongs to exactly one summand, with all its Hodge
multiplicities. At that same root the comparison intertwines
\eqref{normalized}, since the subtracted terms are scalar. All
other summands contribute zero solutions. Extension of constants
and invariance under invertible power series changes of frame give
the assertion over the original fields.
\end{proof}

\subsection{A necessary condition for rationality}\label{necessary}
In dimension $n$ the largest Hodge difference a nontrivial blowup
center can contribute is $m=n-2$. On each variety $Y$ we
take generic formal parameters of type $(p,p)$ and work over the
algebraic closure $\overline F_Y$ of the field generated over $\C$
by the entries of Euler multiplication $U$.

At an eigenvalue $\lambda$ we consider \eqref{normalized} on diagonal
cohomology. For $i=0,1$ the space $L_i$ consists of the values at
$u=0$ of $u^{-i}y$ as $y$ ranges over the solutions in \emph{integral}
powers of $u$ of order at least $i$. Thus $L_0$ and $L_1$ lie
in the same cohomology fiber, and a regular invertible change of
frame acts on both by its constant term.

On an $m$-dimensional center $W$ with $p_g(W)>0$ the point gives
an order zero solution at the unit coordinate $a$, the eigenvalue
of the top forms.
A nonzero curve class $C$ gives an order one solution $uC$ if
$(U-a)C=0$. To force this second solution on a suitable model
we shall use a hypothesis on the \emph{number} of solutions,
now allowing finite ramification.

\begin{theorem}\label{criterion}
Let $Y$ be a smooth projective rational $n$-fold, $n\geq4$, and
let $m=n-2$. Suppose an eigenvalue $\lambda$ of $U$ has multiplicity
$g>0$ on $\bigoplus_{p-q=m}H^{p,q}(Y)$. Then \eqref{normalized}
on $\bigoplus_p H^{p,p}(Y)$ has a power series solution with
nonzero constant term, that is, $L_0\ne0$.

The multiplicity of $\lambda$ on diagonal cohomology is the rank
of the corresponding formal differential summand and may differ
from $g$. If for some positive integer $N$ there is a full set
of Laurent solutions in $u^{1/N}$ at $\lambda$, that is, as many
solutions independent over the constants as this rank, then
\[
                  g=1,\qquad \dim(L_0+L_1)\geq2 .
\]
\end{theorem}

\begin{proof}
By weak factorization \cite[Theorems~0.1.1 and 0.3.1(5)]{AKMW}, a
birational map $Y\dashrightarrow\PP^n$ factors into blowups and
blowdowns through smooth projective varieties. We may omit blowups
along divisors and treat disjoint centers separately. By Proposition~\ref{blowup} we can
follow the Hodge multiplicities of $\lambda$ together with the
number of independent Laurent solutions and the dimensions of
$L_0,L_1,L_0+L_1$. We use the ramification index $N$ of the second
assertion when applicable and $N=1$ otherwise. Under a blowup these data
persist. In the reverse direction they either persist or occur on a
center. Since $\PP^n$ has no Hodge difference $m$, the latter must
happen. The center has dimension at least $m$ by the Hodge difference
and at most $m$ by its codimension. Hence it is an $m$-fold and the
whole difference $m$ comes from $H^{m,0}$.

We may replace this center by any smooth projective birational model
$W$. Indeed all centers in a new weak factorization have dimension
at most $m-2$ and cannot account for this difference. Thus on $W$
there is still an eigenvalue with the prescribed data.

Since $p_g(W)>0$, the variety $W$ is not uniruled.
In each fixed positive degree the image of any evaluation map on
genus-zero stable maps is therefore of dimension less than $m$.
A mark on a contracted subtree has the value of an attaching point
on a nonconstant component, and the maps of bounded degree form
finitely many families.

It follows that any positive-degree primary invariant with an
insertion in $H^{m,0}(W)$ or with a point insertion vanishes.
Indeed, we push the virtual class forward by the product of the
evaluation maps and resolve each cycle in its image. The indicated
projection has rank less than $m$, so the pullback of a holomorphic
$m$-form or of a smooth real top form vanishes. The projection formula
gives the assertion. This argument applies also to nonalgebraic
testing classes.

Only classical products remain. If $a$ denotes the unit coordinate,
Hodge type gives
\begin{equation}\label{point}
 U\omega=a\omega\quad(\omega\in H^{m,0}(W)),\qquad
 U[\mathrm{pt}]=a[\mathrm{pt}] .
\end{equation}
Thus the chosen eigenvalue on $W$ is $a$, and in fact $g=p_g(W)$.
Since $\mu[\mathrm{pt}]=(m/2)[\mathrm{pt}]$, the point class
is a constant solution. This proves the first assertion.

The grading suggests where to look for a second solution. On a
curve class $C$ we have $\mu C=(m/2-1)C$, so $uC$ solves
\eqref{normalized} if $(U-a)C=0$. Even when this last expression
is a nonzero multiple of the point class we obtain a restriction,
since the two classes then span a differential submodule.

Proposition~\ref{separation}, proved in Sections~\ref{canonical}
and~\ref{vanishing}, gives a smooth projective model $W$ and a
rational linear combination of curves with nonzero class
$C\in H^{2m-2}(W,\Q)$ such that
\begin{equation}\label{curveeq}
 (U-a)C=-(K_W\cdot C)[\mathrm{pt}],\qquad
 K_W\cdot C\ne0\quad\text{if }\kappa(W)>0 .
\end{equation}
The class need not be effective. Substituting
$y=\varphi[\mathrm{pt}]+\psi uC$ in \eqref{normalized} gives
\[
                 u\psi'=0,\qquad u\varphi'=-(K_W\cdot C)\psi .
\]
If $K_W\cdot C\ne0$, a second independent solution would require
a logarithm. Indeed a Laurent derivative has zero residue, and
$du/u$ retains nonzero residue under every finite ramification.

This logarithm obstructs a full set of solutions even on the whole
summand at $a$. Indeed, the plane spanned by $[\mathrm{pt}]$ and $uC$
is a differential submodule of that summand. Its projection to every
other formal block is zero by the lowest coefficient of the
intertwining equation, since the leading spectra are disjoint.
A differential submodule of a trivial module over $\overline
F_W((u^{1/N}))$ is trivial. In a horizontal frame we can choose a
basis matrix for the submodule with identity pivot rows. Its
derivative has columns in the submodule and zero pivot rows, hence
is zero. A full set of solutions on the block therefore forces
$K_W\cdot C=0$.

By \eqref{curveeq} this excludes $\kappa(W)>0$, and $p_g(W)>0$
excludes $\kappa(W)<0$. Thus $\kappa(W)=0$. Two independent top forms would
have nonconstant ratio, so $g=p_g(W)=1$. Finally $[\mathrm{pt}]$ and $uC$
are solutions with linearly independent leading coefficients.
The assertion follows by Proposition~\ref{blowup}.
\end{proof}

\section{The hypersurface calculation and the main theorem}\label{ambient}

We apply Theorem~\ref{criterion} to a smooth hypersurface $X$ of
degree $d\geq4$ in the range \eqref{range}. The Hodge difference
$n-2$ singles out the part of the quantum connection that we must
compute. Indeed, weak Lefschetz and duality give the orthogonal
decomposition $H^*(X)=A\oplus V$, where
\[
      A=\langle 1,h,\ldots,h^n\rangle,\qquad V=H^n(X)_{\prim} .
\]
The powers of $h$ here are cup powers, with $(h^i,h^j)=d\,\delta_{i+j,n}$.
The only Hodge summand of difference $n-2$ is $H^{n-1,1}(X)\subset V$.
The twisted normal sequence and the Euler sequence give
\begin{equation}\label{hodge}
 h^{n-1,1}(X)=h^1(T_X(-\iota))=h^0(\OO_X(d-\iota))
                 =\binom{n+1+d-\iota}{d-\iota}.
\end{equation}
Indeed $\Omega_X^{n-1}=T_X(-\iota)$ and the two line bundles
$\OO_X(-\iota)$ and $\OO_X(1-\iota)$ in the restricted Euler sequence
have no sections or intermediate cohomology. Here $n\geq4$.
In particular \eqref{hodge} is positive, and is one precisely when
$\iota=d$. This explains the upper bound on the dimension in the theorem.
For $n\geq2d-1$ the same group vanishes.

\Needspace{9\baselineskip}
\begin{proposition}\label{source}
For $m=n-2$ there is an eigenvalue $\lambda$ of $U$ on $X$ carrying
all of $H^{n-1,1}(X)$. At this eigenvalue the following hold on
$\bigoplus_p H^{p,p}(X)$.
\begin{enumerate}
\item Equation \eqref{normalized} has a full set of solutions over
$\overline F_X((u^{1/(2d)}))$.
\item If $\iota\nmid d$, then $L_0=0$.
\item If $\iota=d$, then $\dim(L_0+L_1)\leq1$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of the main theorem]\phantomsection\label{mainproof}
\pdfbookmark[2]{Proof of the main theorem}{proof.main}
By adjunction and birational superrigidity, as in the introduction,
we may assume $2\leq\iota\leq d$. We assume for a contradiction
that $X$ is rational.
At the eigenvalue of Proposition~\ref{source} the multiplicity on
Hodge difference $n-2$ is $g=h^{n-1,1}(X)>0$. Theorem~\ref{criterion}
gives $L_0\ne0$, so $\iota\mid d$.

Since the equation has a full set of solutions after ramification,
the same theorem gives
\[
                   g=1,\qquad \dim(L_0+L_1)\geq2 .
\]
The equality forces $\iota=d$ by \eqref{hodge}. But in this
case Proposition~\ref{source} gives $\dim(L_0+L_1)\leq1$, a
contradiction.
\end{proof}

\subsection{The eigenvalue on the primitive cohomology}
We begin the proof of Proposition~\ref{source} with parameters in
$A$. Monodromy then determines the action on $V$ from the ambient
algebra. This will suffice in odd dimension. In even dimension
we shall use the ambient solutions to vary the parameters in $V$
as well.

The algebraic monodromy on $V$ is the orthogonal group for $n$
even and the symplectic group for $n$ odd
\cite[Propositions~4.1--4.2 and \S4.2]{ABPZ}. Neither the cubic
surface nor an intersection of two quadrics occurs here.
Deformation invariance makes the Gromov--Witten tensors invariant
under this group. We take loops in the smooth family based at the
given $X$, preserving curve degree. No assertion about the Hodge
group of a general fiber is involved.

At ambient parameters $a\in A$, multiplication by an ambient
vector $x$ preserves $A$ and acts on $V$ by a scalar $\chi(x)$.
This follows from irreducibility and the absence of invariant
vectors in $V$. Associativity and the unit make $\chi$ a character
of the ambient algebra. We set
\[
                     \lambda=\chi(E).
\]
On $V$, \eqref{flat} gives $d\lambda=\chi$. At the small point
$a=0$ we have $\chi(h)=0$ by degree, since $\iota\beta=1$ is impossible
for integral $\beta$. Thus $\lambda$ passes through zero.

\subsection{Orders at the small point}
The point class in Theorem~\ref{criterion} requires a solution of
order zero. Exponents modulo integers would leave the three orders
$0,1,2$ of the quartic sixfold indistinguishable. We shall compute
the actual orders at the small point by reducing to a scalar
equation and showing that the scalar component detects the leading
term in the cohomology frame.

We denote the Novikov variable of a line by $q$. By Givental's
mirror theorem \cite[\S6 and Theorem~9.1]{Giv},
the small ambient $J$-function divided by $z$ is
\[
 e^{h\log q/z}\sum_{\beta\geq0}q^\beta
 \frac{\prod_{i=1}^{d\beta}(dh+iz)}
      {\prod_{i=1}^{\beta}(h+iz)^{n+2}}\pmod {h^{n+1}} .
\]
Here $d<n+1$ and the extra factor $dh$ in the pushforward formula
is removed by identifying ambient cohomology with its image.
The same series appears in \cite[Appendix D.2, (354)--(355)]{Hu}.
In the ratio of successive coefficients the last numerator
factor $d(h+\beta z)$ cancels one factor $h+\beta z$ in the
denominator. The series is therefore annihilated by
\begin{equation}\label{scalar}
 (z\theta)^{n+1}-d^d q\prod_{i=1}^{d-1}(z\theta+zi/d),
                         \qquad \theta=q\partial_q .
\end{equation}

The scalar component in question is the pairing with the unit.
The coefficients in the power basis of the displayed $J$-function
divided by $z$ are the pairings $(1,S)$ of solutions
of $z\theta S=C_h(q)S$ on $A$. Indeed, if we take the gradient of
a scalar component of the big $J$-function before restricting, the
genus-zero second derivative recursion gives the vector equation
and the unit equation gives the pairing. The $n+1$ functions are independent by
their different highest logarithmic powers at zero. Successive
$z\theta$ derivatives of $(1,S)$ pair $S$ with the columns
\[
                    (z\theta+C_h(q))^i1,\qquad 0\leq i\leq n ,
\]
where the derivative acts on the coefficients. These form a
triangular basis with top terms $h^i$, since every positive curve
degree lowers the expected classical degree. The relation
\eqref{scalar} on the pairings is therefore a relation on the
columns themselves, since the $n+1$ vector
solutions form a fundamental matrix. Conversely, a scalar solution
and its derivatives determine the first $n+1$ pairings.
Differentiation recovers the vector equation against the first $n$
columns, and the relation gives it against the last one. This
reconstruction is rational in $q,z$ and works also on formal
solutions at infinity. Setting $z=0$ in the polynomial
relation on columns gives
\[
                   h^{\star(n+1)}=d^d q h^{\star(d-1)} .
\]
In particular, for $q\ne0$, $U=\iota C_h(q)$ is cyclic on $A$, with a single block
of length $r=d-1$ at zero and $\iota$ simple nonzero eigenvalues.

The scalar equation governs variation in $q$, whereas
\eqref{normalized} is an equation in $u$. Homogeneity relates the
two. We remove the shift $m/2$ in \eqref{normalized} by writing
$y=u^{m/2}Y$ and make the substitution
\[
                        x=q/u^\iota,\qquad Y=u^{-\mu}S(x).
\]
The identity $u^\mu C_h(q)u^{-\mu}=u C_h(x)$ follows from the
grading. The equation for $S$ is $x\partial_x S=-C_h(x)S$.
Thus \eqref{scalar} is used with $z=-1$, and the scalar equation
in $\theta_x=x\partial_x$ is
\[
 \left(\theta_x^{n+1}-(-1)^\iota d^d x
           \prod_{i=1}^{d-1}(\theta_x+i/d)\right)(1,S)=0 .
\]
This is the hypersurface operator studied by Cruz Morales and
van der Put \cite[\S4, (2)]{CV}, with their variable equal to
$(-1)^\iota x$. For each $1\leq k<d$ there is a formal solution
$x^{-k/d}(1+\sum_{l\geq1}a_l x^{-l})$. At every step the denominator
contains the factors $-k/d-l+i/d$, none zero for $l\geq1$.
After reconstruction each vector $Y$ has powers in a single coset
modulo $\Z$.

We can now read the order of $Y$ from $(1,Y)$. Its leading
coefficient belongs to $\ker U$, and pairing with $1$ is injective
on this kernel. Indeed a vector there orthogonal to $1$ would be
orthogonal to every $U^i1$ by self-adjointness, hence zero by
cyclicity. Since $(1,Y)=u^{-n/2}(1,S)$, the actual orders are
\begin{equation}\label{orders}
       j_k=-\frac n2+\frac{\iota k}{d},\qquad 1\leq k<d .
\end{equation}
They are distinct as numbers even if some coincide modulo integers.
This gives $r$ independent solutions and exhausts the block.

\subsection{Variation of ambient parameters}
Two features of the small point must persist under deformation.
The zero eigenvalue must retain its multiplicity at the moving root
$\lambda$, and transport of solutions must preserve their orders.
Both follow from cyclicity. For the first we use a formal version
of the Euler flows of \cite[Appendix~A]{CCKKM}.

We now set $q=1$, retaining the formal hyperplane parameter.
This specialization preserves the generic data. For
a fixed monomial in the other variables, the dimension equation
leaves at most one curve degree per entry since $\iota>0$, and
finitely many in any polynomial in the entries. These degrees
are recovered from the independent exponentials in the divisor
variable as in \eqref{entries}. Thus setting $q=1$ embeds $F_X$
in the fraction field of the formal germ. We may compute there
and apply extension of constants.

The powers $1,U1,\ldots,U^n1$ are still a frame on the ambient
germ. For an ambient tangent $x$
we therefore have $C_x=P_x(U)$ on $A$, with a polynomial of degree
at most $n$. Applying $\chi$ to $x=P_x(U)1$ gives
$\chi(x)=P_x(\lambda)$. Along a path with tangent
$x$, we write $P_x(T)=\sum_i p_iT^i$. Then \eqref{flat} gives
\[
 \dot U=P_x(U)+[U,B],\qquad
 B=\sum_i p_i\sum_{b=0}^{i-1}U^b\mu U^{i-1-b}.
\]
In the moving frame $G'=-BG$, $G(0)=1$, the equation becomes
$\dot L=P_x(L)$ for $L=G^{-1}UG$. Hence $L$ is the scalar flow
applied to the initial matrix. If $\varphi$ is this flow, then
$\varphi(T)-\varphi(\lambda_0)$ is $T-\lambda_0$ times a unit on
the block of any initial eigenvalue $\lambda_0$, since the initial
value derivative starts at one. Thus Jordan lengths are preserved.
The root through zero is $\lambda$, since
$\dot\lambda=P_x(\lambda)$. One may take the straight path to a
formal endpoint, solving by degree in the endpoint variables.

We extend each solution of order $j_k$ by solving
\begin{equation}\label{bulk}
 \partial_xY=-\frac{C_x-\chi(x)}uY,\qquad
 (U-\lambda)Y=u(u\partial_u+\mu)Y .
\end{equation}
Compatibility follows from \eqref{flat} and $\chi=d\lambda$.
Successive differentiations in the parameters appear to introduce
arbitrarily high poles in $u$. Cyclicity removes this difficulty.
Since $P_x(U)-P_x(\lambda)$ is divisible by $U-\lambda$, the
second equation absorbs the factor $1/u$ in the first, giving
\begin{equation}\label{transport}
 \partial_xY=-Q_x(U)(u\partial_u+\mu)Y,\qquad
 Q_x(T)=\frac{P_x(T)-P_x(\lambda)}{T-\lambda}.
\end{equation}
Induction in parameter degree now preserves both the lower bound
$j_k$ and the coset of powers. The first coefficient remains nonzero
by specialization. Thus these are Laurent series over the formal
base, and multiplying by $u^{m/2}$ gives \eqref{introorders}.

\begin{proof}[Proof of Proposition~\ref{source} for odd $n$]
If $n$ is odd, then $\bigoplus_p H^{p,p}(X)=A$. We have found a
full set of solutions at $\lambda$ on this space. Since the orders
in \eqref{introorders} are distinct, the order of every nonzero
linear combination is one of them. Order zero is possible only if
$\iota k=d$. The case $\iota=d$ would give even $n$.
\end{proof}

For instance, on a quintic fivefold $h^{4,1}=84$ and none of the
four orders in the introduction is zero. The point class on the
putative threefold center already gives a contradiction.

\section{Deformation in the primitive directions}\label{deformation}

We now turn to even $n$. The parameters of type $(p,p)$ can
have a primitive component, so the calculation on the ambient
subspace no longer suffices. We shall extend the ambient family
in the primitive directions while keeping the underlying meromorphic
connection fixed.

In Section~\ref{comparison} it was the preservation of the
cohomology lattice that allowed us to compare orders and leading
coefficients. Here we shall \emph{vary} the lattice. This lets us
use the Laurent solutions we already have and compute how their
leading terms change. The problem is to choose a lattice for which
the connection again comes from a potential. We construct one in
this section and identify its potential with the geometric one
in Section~\ref{uniqueness}.

The primitive pairing is symmetric. By monodromy, the genus-zero
potential is orthogonally invariant up to its quadratic ambiguity.
In flat coordinates $(a,\xi)\in A\oplus V$ it has the form
\[
                        f(a,R),\qquad R=(\xi,\xi)/2 .
\]
Indeed an invariant polynomial of one vector is a polynomial in
its norm, by restriction to a line and transitivity on nonzero norm
quadrics. This applies to each homogeneous term of the potential.
We shall need
$\dim V\geq3$, which follows from
\[
             \dim V=\frac{(d-1)^{n+2}+d-1}{d}
\]
obtained by integrating the degree $n$ part of $(1+h)^{n+2}/(1+dh)$
and subtracting the ambient contribution.

Our starting data are the ambient connection and its character.
The passage from a meromorphic connection to a product by means
of a distinguished section is familiar from the unfolding theory
of Hertling and Manin \cite[Theorems~4.2 and 4.5]{HM}. Here both
the lattice and the flat coordinates can be constructed directly.
We use $(\alpha,s)$ for the parameters in the construction and
reserve $(a,\xi)$ for the resulting flat coordinates.

\subsection{An isotropic solution}
We start with the ambient family on $A$ with parameter $\alpha$
and extend it to $V$ by the scalar action of $\chi$. Thus the matrices on $V$ are
$\chi(x)\id$ in ambient direction $x$, $\lambda\id$ for $U$, and
zero for $\mu$. On pulling the connection back to $(\alpha,s)$,
$s\in V$, we obtain ordinary differentiation in the new directions.

In a quantum connection, the coefficient of $1/u$ in a primitive
direction $b$ must give multiplication by $b$. At the origin we
already know this operator. It takes $x\in A$ to $\chi(x)b$, and
by adjointness and orthogonal invariance it takes $b'\in V$ to
$(b,b')$ times the vector dual to $\chi$. We therefore seek a
column of the ambient connection whose leading term at the origin
is this dual vector and which transforms in the ambient directions
in the same way as a primitive vector.

The first equation of \eqref{bulk} is precisely the equation for
such a column, viewed as a map from the scalar connection to the
ambient one. To obtain commuting operators in the different
primitive directions we shall use a column isotropic for the
pairing between the fibers at $u$ and $-u$. The solution of
largest order has this property. With $j=j_{d-1}$ as in \eqref{orders},
we write this solution as $u^j\widehat w(u)$, suppressing $\alpha$. By
\eqref{transport} we have $\widehat w(u)=w+O(u)$ with
\begin{equation}\label{W}
 \partial_x\widehat w=-\frac{C_x-\chi(x)}u\widehat w,\qquad
 \left(\partial_u-\frac{U-\lambda}{u^2}+\frac{\mu}u\right)\widehat w
                         =-\frac ju\widehat w .
\end{equation}
The vector $w$ spans the kernel of $U-\lambda$ on $A$.
By cyclicity, $C_xw=\chi(x)w$ for every ambient $x$, so
$(x,w)=(1,w)\chi(x)$. We scale $\widehat w$ by a constant so that
$(1,w)=1$ at the origin. There $w$ is dual to $\chi$, and $(1,w)$
remains a unit on the ambient germ.

We claim that $(\widehat w(u),\widehat w(-u))=0$. Indeed $U$
is self-adjoint and $\mu$ skew-adjoint, so \eqref{W} makes this
even series a constant in $u$ times $u^{-2j}$.
If $\iota<d$, $j$ is nonintegral and no such even power occurs. If
$\iota=d$, then $j=0$ and $(w,w)=0$ since $w$ also lies in the image
of $U-\lambda$ on the block of length $r=d-1$.

\subsection{Changing the lattice}
To lift multiplication by $b$ at the origin, we replace $w$ in
the map $b'\mapsto(b,b')w$ from $V$ to $A$ by $\widehat w(u)$.
The map in the other direction is its adjoint at $-u$. With a
star denoting metric dual or adjoint, we thus obtain
\[
                    A_b=\widehat w(u)b^*+b\widehat w(-u)^* .
\]
Thus $A_b(-u)^*=A_b(u)$, and isotropy gives
\[
      A_b A_{b'}=(b,b')\widehat w(u)\widehat w(-u)^*,\qquad
      A_b A_{b'} A_{b''}=0 .
\]
In particular these operators commute. To introduce the desired
simple pole in each primitive direction we can therefore take
a frame $G$ satisfying $G^{-1}\partial_b G=A_b/u$. With the
identity as initial value at $s=0$ this gives
\[
          G=\exp(A_s/u)=1+\frac{A_s}u+\frac{(s,s)}{2u^2}
                      \widehat w(u)\widehat w(-u)^* .
\]
The adjoint identity implies $G(-u)^*G(u)=1$. The columns of $G$
generate our new lattice at zero.

It remains to check that this change of lattice respects the pole
bounds in the ambient directions and in $u$.
In the induced connection on endomorphisms, $A_s$ is parallel
in $\alpha$ and the covariant $u$-derivative of $A_s/u$ is
$-(1+j)A_s/u^2$. Both statements follow from \eqref{W}, using the
opposite pairing to dualize the equation at $-u$. In particular
the derivative commutes with the exponent. In the $G$ frame
the parameter poles are at most simple and the $u$-pole at most
double. The coefficients of $1/u$ in the parameter directions
and of $-1/u^2$ in the $u$ direction are respectively
\begin{equation}\label{leading}
 \widehat C_x=C_x\oplus\chi(x)\id_V,\qquad
 \widehat C_b=w b^*+b w^*,\qquad
 \widehat U=(U\oplus\lambda\id_V)+(1+j)\widehat C_s .
\end{equation}
Here $x$ is ambient, $b$ primitive, and the unadorned $U,C_x$ on
the right act on $A$.

The frame $G$ gives the required pole bounds at zero, but the
connection can still have regular terms there. To eliminate them
and recover the prescribed residue $\mu$ in \eqref{conn}, we
choose a frame of the same lattice normalized at infinity. We seek
a factorization
\begin{equation}\label{factor}
                  H=GB,\qquad H=1+O(u^{-1})\ \text{at infinity},
\end{equation}
where $H$ is polynomial in $u^{-1}$ and $B$ is invertible and
regular at zero. Both equal the identity at $s=0$. In homogeneous
degree $l>0$ in $s$, the strictly negative and nonnegative parts
of $\sum_{i=1}^lG_iB_{l-i}$ in $u$ are $H_l$ and $-B_l$,
respectively. This proves existence and uniqueness by induction.
The matrix $H$ has a pole of order at most two at $u=0$.
The same holds for $H^{-1}=B^{-1}G^{-1}$,
whose expansion at infinity exists by inversion in $s$.

The opposite pairing in the $H$ frame is regular at zero by $B$
and constant at infinity up to negative powers by $H$. Hence it
is the original metric. For the same reason the connection has
exactly the form
\[
                  d+C'/u,\qquad \partial_u-U'/u^2+\mu/u ,
\]
where $d$ acts on parameters. Indeed at infinity the parameter
part has zero constant term and the residue in $u$ is unchanged.
At zero the pole bounds just proved apply. For all $(\alpha,s)$
the leading matrices are
\[
 C'=(B|_{u=0})^{-1}\widehat C\,(B|_{u=0}),\qquad
 U'=(B|_{u=0})^{-1}\widehat U\,(B|_{u=0}).
\]
Evaluation of $B$ at $u=0$ leaves both parameters $\alpha,s$ free.
Restricting the family to $s=0$ gives $B=G=H=1$ as series in $u$.

Multiplication by a tangent vector must take the unit to that
vector. This determines the differential of the flat coordinates.
Since flatness gives $dC'=0$, we may set
\[
                     d(a,\xi)=C'1,\qquad (a,\xi)(0,0)=0 .
\]
The differential is the identity at the origin by \eqref{leading}.
The commuting matrices $C'_x$ now give an associative product with
unit $1$. Indeed their span evaluates bijectively on $1$, and
an endomorphism commuting with them is determined by its value on
$1$ since the vectors $C'_x1$ span. Thus their span contains their
products, the identity and $U'$. The pairing makes these matrices
self-adjoint. In the new coordinates the product tensor is symmetric,
and $dC'=0$ makes its first derivatives symmetric as well. Formal
integration gives a potential $f$.

The Euler field $E'=U'1$ has constant term $\iota h$. Applying
\eqref{flat} to $1$ yields $\partial E'=(1-n/2)\id-\mu$, and
hence $\mathcal L_{E'}(\star)=\star$. Equivalently
\begin{equation}\label{homogeneity}
                 E'f=(3-n)f\quad\text{modulo quadratic terms}
\end{equation}
where the ambiguity has degree at most two. The construction is
orthogonally equivariant, so $f=f(a,R)$ after a choice of these
terms. Along $s=0$ we have $C'_x1=x$ for every ambient $x$,
so $(a,\xi)=(\alpha,0)$ there. Thus $f(a,0)$
can be taken equal to the ambient potential, and
$d_a f_R(a,0)=\chi$ by the scalar action on $V$. We normalize both
potentials by requiring $f_R(0,0)=0$. They then agree through first
order in $R$.

\subsection{The algebra in the original parameters}\label{algebra}
We will need the kernel of the character to construct infinitesimal
variations of the potential, and the Jordan blocks of Euler
multiplication to locate the leading coefficients of solutions.
Both can be computed before the change to flat coordinates.

In the coordinates $(\alpha,s)$ the tangent algebra can be read
directly from \eqref{leading}, since the common conjugation does
not affect composition. The identities $C_xw=\chi(x)w$ and
$(x,w)=(1,w)\chi(x)$ give $(1,w)C_w=ww^*$ on $A$ and
$\chi(w)=0$, the latter by isotropy.
Multiplying two primitive matrices in \eqref{leading} gives
$(b,b')ww^*$, extended by zero on $V$. Thus the
ambient algebra is unchanged and
\begin{equation}\label{table}
 x\star b=\chi(x)b,\qquad b\star b'=(b,b')(1,w)w,\qquad
 E'=E_A+(1+j)\sum s_i\partial_{s_i},
\end{equation}
where $E_A$ is the ambient Euler field in $\alpha$.

For a fixed $p\in V$ of norm one, the subspace $s=\sigma p$ corresponds
to $\xi=tp$ by orthogonal equivariance. We call this the radial
subspace and the directions perpendicular to $p$ in $V$ transverse.
The radial tangent space is closed under the product. In the ambient
factor at $\lambda$ we denote the local unit by $e$ and set
$L=e\star E_A-\lambda e$. Over the formal
parameter ring this factor has basis $e,L,\ldots,L^{r-1}$, with
$L^r=0$, by the ambient flow calculation. The other roots stay
separated by units. The vector $w$ is a unit multiple of $L^{r-1}$.
Writing $b=\partial_\sigma$ for the added generator, we have
\begin{equation}\label{localalgebra}
          Lb=0,\qquad b^2=\text{a unit times }L^{r-1}.
\end{equation}
Multiplication here is in the tangent algebra. The kernel $J=(L,b)$
of the character on this factor has square $(L^2)$ and annihilator
the line generated by $L^{r-1}$, as $r\geq3$. These statements
are relative to the parameter ring. They follow from the displayed
basis with $b$ adjoined.

The two generators of $J/J^2$ will give the two derivations at
the character used in Section~\ref{uniqueness}. The relations
\eqref{localalgebra} also show how little the Jordan form has
changed. The endomorphism $U'-\lambda$ has blocks of lengths
$r,1$ on this factor over the fraction field. It is multiplication
by $L+(1+j)\sigma b$, whose $r$th power vanishes and whose
$(r-1)$st power is nonzero already at $\sigma=0$. On $p^\perp$
in $V$ the Euler endomorphism is scalar $\lambda$. Thus the
primitive direction has added one block of length one to the
radial algebra at $\lambda$. We shall use the resulting partition
$(r,1)$ to constrain the leading coefficients in orders zero
and one.

\section{Identification with the Gromov--Witten potential}\label{uniqueness}

The construction so far uses no invariants with more than two
primitive insertions. To apply it to a fixed hypersurface, we have
to recover all of them.

\begin{proposition}\label{identification}
With the normalization of Section~\ref{deformation}, the potential
$f(a,R)$ constructed there agrees to all orders with the genus-zero
Gromov--Witten potential of $X$.
\end{proposition}

The problem of determining the pure primitive invariants from the
reduced associativity equations was studied by Hu
\cite[Theorems~5.13--5.14, \S10 and Appendix~D]{Hu}, who computed
the invariant with four primitive insertions \cite[\S7.1]{Hu}.
We use two of these equations. The first determines each coefficient
of $R^k$ up to its value at $a=0$. To see what the second equation
says about these constants we construct variations of $f$ that
change them arbitrarily to first order. A variation starting at
$R^k$ then gives a quadratic obstruction at $R^{2k-3}$. This is
the double root predicted in \cite[Conjecture~10.3(i)]{Hu}.
The calculation takes place before imposing any restrictions on
the constants from integrality of curve degrees.

\subsection{Reconstruction up to the primitive constants}
We work in flat coordinates $(a,tp)$ on $A\oplus\C p$, with $(p,p)=1$
and $R=t^2/2$. In this section $E$ denotes the Euler field in
these coordinates. We write
\[
           \phi=f_R,\qquad v=\grad\phi,\qquad
           \chi=d\phi .
\]
Unless marked by a subscript $A$, gradients and Hessians include
the $t$ direction. The notation $\chi$ extends the ambient character.
Indeed for orthogonal unit vectors $c,c'$ perpendicular to $p$ in
$V$, differentiation of $f(a,(\xi,\xi)/2)$ gives
\[
 c\star c=v,\qquad c\star c'=0,\qquad x\star c=\chi(x)c
                      \quad(x\in A\oplus\C p).
\]
Associativity implies $C_xv=\chi(x)v$ and $\chi(v)=0$, the latter
by multiplying $c\star c$ by $c'$. Thus, for constant ambient
directions $x,z$,
\begin{align}
 (\grad_A\phi,\grad_A f_{xz})+2R\phi_R\phi_{xz}
                   &=\phi_x\phi_z, \label{character}\\
 (\grad_A\phi,\grad_A\phi)+2R\phi_R^2&=0 .\label{null}
\end{align}
These are the two equations of \cite[(13a)--(13b)]{Hu} that we
need. They hold for the constructed and the geometric potentials.
So do the unit equation and \eqref{homogeneity}, with $ER=(2-n)R$.

We compare two candidates for the potential that satisfy the unit
and Euler equations and differ by $R^l b(a)+O(R^{l+1})$, $l\geq2$.
If both satisfy
\eqref{character} through degree $l-1$ in $R$, subtracting the
coefficients of $R^{l-1}$ and dividing by $l$ gives
\begin{equation}\label{triangular}
 db(x\star_0 z)-\chi_0(x)db(z)-\chi_0(z)db(x)
                +2(l-1)b\,\partial_x\partial_z\phi(a,0)=0 .
\end{equation}
The subscript zero means restriction to $R=0$. The last term
comes from differentiating $R^lb$ twice in $R$. By the unit and
Euler equations,
\[
 db(1)=0,\qquad db(E_A)=(3-n-l(2-n))b .
\]
Putting $x=E_A$ and $z=U^i1$ in the tensor identity
\eqref{triangular} determines $db(U^{i+1}1)$ successively as
multiples of $b$. Since these powers form a frame, $db=b\omega$
for a formal one-form $\omega$. Thus $b(0)=0$ forces $b=0$ by
considering the lowest homogeneous term. In particular at each
order only the value at $a=0$ needs to be determined.

The difficulty is that the constants can be varied freely in
the linearized equations. We shall exploit this freedom to isolate
the first nonlinear term in \eqref{null}.

\subsection{Derivations at the character}
The first three terms of \eqref{triangular} measure the failure
of $db$ to be a derivation at $\chi_0$. To construct the variations
we use derivations of the full radial algebra of the constructed
potential. A one-form $\ell$ is a derivation at $\chi$ if
\begin{equation}\label{der}
       \ell(x\star z)=\chi(x)\ell(z)+\chi(z)\ell(x).
\end{equation}
The two generators of $J/J^2$ in \eqref{localalgebra} give two
independent derivations at $\chi$. By integrating them in the
original coordinates of the construction we can prescribe the
variation along the primitive line.

\begin{lemma}\label{variations}
Given $d_0(R)=O(R^k)$, $k\geq2$, there is an even function
$\psi(a,t)$ with $E\psi=\psi$ such that $d\psi$ satisfies
\eqref{der}, $v\psi=0$, and
\[
               \Delta f=R\psi=O(R^k),\qquad
               \Delta f(0,R)=d_0(R).
\]
\end{lemma}

\begin{proof}
We return to the coordinates $(\alpha,\sigma)$ of Section~\ref{algebra}.
On the ambient germ we define a one-form by
\[
                      \theta(P(U)1)=P'(\lambda)
\]
where the prime is the polynomial derivative. This is well defined
because the characteristic relation has a multiple root at $\lambda$.
It is a derivation at the character.

To check that $\theta$ is closed we use the vector fields
$X_i=U^i1$, $i\geq0$. By
\eqref{flat},
\[
 \partial_{X_i}X_j
   =jX_{i+j-1}+\sum_{b=0}^{j-1} U^b[U^i,\mu]U^{j-1-b}1 .
\]
Expanding the commutator in terms of $[U,\mu]$ makes the sum
symmetric in $i,j$. Thus $[X_i,X_j]=(j-i)X_{i+j-1}$, with the
bracket of $X_0$ with itself zero. Since $X_i\lambda=\lambda^i$
and $\theta(X_j)=j\lambda^{j-1}$, polynomial differentiation gives
\[
 X_i(\theta(X_j))-X_j(\theta(X_i))=\theta([X_i,X_j]).
\]
The first $n+1$ fields form a frame, as required.

In the enlarged algebra the character is still the old one on
ambient vectors and vanishes on $\partial_\sigma$, by the action
on a transverse vector in \eqref{table}. The pullback of $\theta$
and the form $d\sigma$ are both derivations. Indeed they vanish on
the other factors, on $e$ and on $J^2$ in \eqref{localalgebra}.
They also annihilate $v$, which spans the annihilator of $J$
in this factor since $C_xv=\chi(x)v$ and $(v,1)=1$.

Since $\theta$ is closed, there is a unique formal unit $T$ with
$d\log T=\theta$ and $T(0)=1$. By
\eqref{table}, $ET=T$ and $E\sigma=(1+j)\sigma$. Hence
\[
                    S=\sigma T^{-(1+j)}
\]
has weight zero. In flat coordinates $T$ is even in $t$, and $S$
is $t$ times an even unit by reflection and the invertible coordinate
change. For any series $g$, the function $\psi=Tg(S)$ satisfies
$E\psi=\psi$ and its differential is a combination of the two
derivations. The prescribed value on $a=0$ determines $g$ by
$g(S(0,t))=d_0(R)/(RT(0,t))$. Since $S(0,t)$ is odd with invertible
linear term, $g$ is even of order at least $2k-2$. As $t$ divides $S$ throughout
the germ, the desired bound holds for every $a$.
\end{proof}

\subsection{The linearized equations}
We show that the variation in Lemma~\ref{variations} solves the
linearizations of both \eqref{character} and \eqref{null}. It
already satisfies the homogeneous unit and Euler equations, since
a derivation kills the unit and $ER=(2-n)R$.

We use the metric to view the Hessian as a self-adjoint operator.
Dualizing \eqref{der} gives
\[
                 C_x\grad\psi=\chi(x)\grad\psi+\psi_xv .
\]
On the radial subspace, differentiating $f_t=t\phi$ gives
$C_p=t\Hess(\phi)+vp^*+pv^*$. Applying this to $\grad\psi$ and
using $(v,\grad\psi)=0$ and $\chi(p)=t\phi_R$, we get
\begin{equation}\label{hessian}
              \Hess(\phi)\grad\psi=\phi_R\grad\psi
\end{equation}
after cancellation of $t$. Differentiating $v\psi=0$ now yields
\[
          \Hess(\psi)(v,x)=-\phi_R\psi_x .
\]
In particular $v(\psi_t)=-\phi_R\psi_t$ and $v(t)=t\phi_R$.
It follows that
\[
                  v(\Delta f_R)=v(\psi+t\psi_t/2)=0 ,
\]
which is the linearization of \eqref{null}.

For constant ambient vectors $x,z$ we write
\[
 B(\ell)=\ell(x\star z)-\chi(x)\ell(z)-\chi(z)\ell(x).
\]
The first variation of \eqref{character}, with the right side
subtracted, is
\begin{equation}\label{variation}
       \partial^3(\Delta f)(v,x,z)+B\bigl(d(\Delta f_R)\bigr).
\end{equation}
Here $\partial^3$ is the flat third derivative tensor. To exhibit the
cancellation we write $D=(\partial_x\partial_zv,\grad\psi)$. Differentiating
\eqref{hessian} in $x$ and pairing with $z$ gives
\[
            (\partial_zv,\partial_x\grad\psi)=\phi_{Rx}\psi_z+\phi_R\psi_{xz}-D .
\]
Differentiating $v\psi=0$ twice and substituting this expression
and its transpose gives
\[
          v(\psi_{xz})+2\phi_R\psi_{xz}
                       =D-\phi_{Rx}\psi_z-\phi_{Rz}\psi_x .
\]
Since $v(R)=2R\phi_R$, the first term of \eqref{variation} is
$R$ times the right hand side.

For the other term we differentiate $B(d\psi)=0$ in $t$. We have
$\partial_t\chi(x)=t\phi_{Rx}$ and
\[
       ((\partial_t C_x)z,\grad\psi)=tD+\psi_t\phi_{xz}
\]
by $f_t=t\phi$. Thus
\[
 B(d\psi_t)=t(\phi_{Rx}\psi_z+\phi_{Rz}\psi_x-D)-\psi_t\phi_{xz}.
\]
The last summand cancels against the contribution of
$\psi_t\,dt$ in $d(t\psi_t)$, since $B(dt)=t\phi_{xz}$. We obtain
\[
 B\bigl(d(\psi+t\psi_t/2)\bigr)
                  =R(\phi_{Rx}\psi_z+\phi_{Rz}\psi_x-D).
\]
This proves the assertion. The use of the full radial metric in
the intermediate identities is essential.

\subsection{The first discrepancy}
We denote the geometric potential by $\widetilde f$. If it differs
from $f$, \eqref{triangular} shows that the series
$\widetilde f(0,R)-f(0,R)$ is nonzero. Its first term has the form
$cR^k$ with $k\geq2$. We use the entire difference as $d_0$ in
Lemma~\ref{variations}, so the potential $f+\Delta f$ agrees
with $\widetilde f$ along the primitive line.

The only errors in \eqref{character} for $f+\Delta f$ are quadratic
in $\Delta f$. The pairing of $\grad_A\Delta f_R$ with
$\grad_A\Delta f_{xz}$ has order at least $2k-1$ in $R$, and
\[
      2R\,\Delta f_{RR}\Delta f_{R,xz}-\Delta f_{R,x}\Delta f_{R,z}
\]
has order at least $2k-2$. Thus $f+\Delta f$ satisfies
\eqref{character} through $R^{2k-3}$. For $l=2,\ldots,2k-2$,
we subtract the character equations for $\widetilde f$ and
$f+\Delta f$ at order $R^{l-1}$. If the potentials agree
through $R^{l-1}$, the coefficient $b(a)$ of $R^l$ in their
difference satisfies \eqref{triangular}. Agreement on the primitive
line gives $b(0)=0$, hence $b=0$ on the whole ambient germ.
Induction gives
\[
                 \widetilde f=f+\Delta f+O(R^{2k-1}).
\]
We need this agreement on the full germ because \eqref{null}
involves ambient derivatives. Agreement through $R^{2k-2}$ suffices
to compare its coefficient of $R^{2k-3}$, since the term with
second derivatives in $R$ carries a factor $R$.
For $f+\Delta f$ the entire error in \eqref{null} is
\[
             (\grad_A\Delta f_R,\grad_A\Delta f_R)
                             +2R(\Delta f_{RR})^2 .
\]
The first term starts at $R^{2k-2}$. Thus the coefficient of
$R^{2k-3}$ at $a=0$ comes entirely from the square. Since
$\widetilde f$ satisfies \eqref{null}, we obtain
\[
                        0=2k^2(k-1)^2c^2 .
\]
This contradicts the choice of $c$ and proves
Proposition~\ref{identification}.\qed

\subsection{Completion of the proof of Proposition~\ref{source}}\label{completion}
Proposition~\ref{identification} allows us to apply the change of
lattice in Section~\ref{deformation} to the quantum connection
of $X$. It remains to show that at the eigenvalue on $H^{n-1,1}(X)$
the equation on diagonal cohomology has a full set of solutions.
For $\iota\nmid d$ we must exclude order zero, and
for $\iota=d$ we must show that the leading coefficients in
orders zero and one lie on a common line.

For our fixed hypersurface the parameter space is
$A\oplus V^{n/2,n/2}$, where the second summand
denotes the primitive part of this type. Its pairing is
nondegenerate by Hodge duality. If this summand is zero the ambient
calculation suffices, with all leading coefficients on the kernel
line. Otherwise we adjoin a square root of $(\xi,\xi)$ to the
fraction field of the full parameter space and set
$p=\xi/\sqrt{(\xi,\xi)}$. This is legitimate since the norm of
the generic vector is nonzero. Equivalently one can substitute
$\xi=tp$ with $p$ generic on the unit quadric. The substitution
is faithful degree by degree, since scalar multiples of that quadric
are dense. In rank one either choice of sign suffices.

The coordinate change of Section~\ref{deformation} is orthogonally
equivariant, so $s$ is parallel to $p$. The change of frame $H$
and its inverse preserve the diagonal cohomology and are the identity
on the transverse primitive space, as is seen first for $G$ and
then by uniqueness of the factorization. In particular $H^{n-1,1}(X)$
is transverse and has eigenvalue $\lambda$. On the diagonal part
the meromorphic frame change identifies the connection with the
ambient one and the added scalar lines. It gives a full set of
solutions over the field of Laurent series in $u^{1/(2d)}$ by \eqref{orders}.
The multiplicity is $r+\dim V^{n/2,n/2}$ by \eqref{localalgebra}.

Counting solutions only used meromorphic equivalence. To determine
their orders we return to the original cohomology lattice.
We first treat the case $\iota\nmid d$. Here $n\geq6$, $j$ is nonintegral,
and the change from old solutions to new ones is $B^{-1}G^{-1}$
in \eqref{factor}. Since the shift $m/2$ is integral, we can work
with the unshifted equation. For an ambient Laurent solution $Y$ in integral powers,
$(Y,\widehat w(-u))$ is a constant times $u^{-j}$ by \eqref{W}, hence zero.
Thus $G^{-1}Y=Y$. The integral orders in \eqref{orders} are at
least $2-n/2$, since an integral $\iota k/d$ cannot be one. These
columns span the integral solutions by the decomposition into
cosets of powers. A constant solution $b$ on a primitive line becomes
$b-(s,b)\widehat w(u)/u$, of order at least $-1$. The regular invertible
$B^{-1}$ preserves orders. Both lower bounds are strictly greater
than $-m/2$, so after the shift $L_0=0$.

Finally, when $\iota=d$ we have $m=2d-4\geq4$. Orders zero and one in
\eqref{normalized} correspond to strictly negative orders before
the shift. Transverse solutions before the shift are constant.
The leading coefficient of any negative-order solution is therefore
in the kernel of $U-\lambda$ on the radial space $A\oplus\C p$.
It is isotropic, since the opposite pairing of the solution with
itself is constant and its lowest possible power has negative order.
By the partition $(r,1)$ this kernel has dimension two, and the
radical of its pairing is one-dimensional. Indeed self-adjointness
identifies the radical with the intersection of kernel and image.
The quotient is a nondegenerate line, so every isotropic vector
lies in the radical. Both $L_0$ and $L_1$ lie on this same line.
This completes the proof of Proposition~\ref{source}.\qed

\section{A curve class with no quantum corrections}\label{canonical}

We return to the blowup center in Theorem~\ref{criterion}. The
point class gave an order zero solution because curves of genus zero
do not cover the center. A curve on the center may well meet their
locus. To obtain \eqref{curveeq} we shall choose its class by
imposing finitely many intersection conditions.

Let $W$ be a connected smooth projective $m$-fold with $m\geq2$ and
$p_g(W)>0$. We identify curve classes with their Poincar\'e duals.
For a nonzero genus-zero invariant of class $\beta$ with $k$ primary
insertions, one a curve class and the others of positive even degree,
the dimension constraint gives
\[
           m-3-K_W\cdot\beta+k\ \geq\ m-1+(k-1).
\]
Thus $K_W\cdot\beta<0$. On a model where the moving part of a
pluricanonical system is free, some component of the curve must
lie in a fixed divisor. The difficulty is that the mark carrying
our insertion may lie on a different component. The following
lemma, proved in Section~\ref{vanishing}, deals with this issue.
We allow descendants because they enter when one passes from relative
to absolute invariants.

\Needspace{11\baselineskip}
\begin{lemma}\label{marked}
Suppose that on a smooth projective $m$-fold $W$ we have
\begin{equation}\label{decomp}
        \ell K_W\equiv M+\sum_i f_iF_i,\qquad
              \ell>0,\quad M\text{ nef},\quad f_i>0 ,
\end{equation}
with $F_i$ smooth connected divisors. Let
$\alpha\in H^{2m-2}(W,\Q)$ restrict to zero on every $F_i$.
Then every connected genus-zero invariant of nonzero effective
class with a distinguished primary insertion $\alpha$ vanishes
if all other insertions are $\tau_a(\xi)$ with $a\geq0$ and
$\xi$ homogeneous of cohomological degree at least two.
\end{lemma}

Since $F_i$ is connected, a curve class $C$ restricts to zero on
$F_i$ precisely when $F_i\cdot C=0$. We must impose all these
conditions at once while controlling the intersection with $K_W$.

\begin{proposition}\label{separation}
Let $W$ be a connected smooth projective $m$-fold with $m\geq2$ and
$p_g(W)>0$. After replacing $W$ by a smooth projective birational
model there is a rational linear combination of curves with
nonzero class $C\in H^{2m-2}(W,\Q)$ such that
\[
       x\star_\tau C=x\smile C \qquad (x\in H^{\mathrm{even}}(W))
\]
for all parameters $\tau$ of type $(p,p)$. If $\kappa(W)>0$, we
can arrange that $K_W\cdot C\ne0$.
\end{proposition}

\begin{proof}
By numerical duality, the intersection conditions leave a nonzero
class of curves available as soon as the $F_i$ span a proper
subspace of the numerical divisor space. When $\kappa(W)>0$
we need the stronger assertion that $K_W$ lies outside this span,
or equivalently, by \eqref{decomp}, that the moving part $M$ does.
We choose a model on which the fixed multiplicities are known
for all multiples of a single pluricanonical system.

We first treat the case $\kappa(W)>0$. The canonical ring is finitely generated
by Birkar, Cascini, Hacon and McKernan
\cite[Corollary~1.1.2]{BCHM}, applied to the smooth pair $(W,0)$.
No bigness assumption is needed in this corollary. For sufficiently
divisible $\ell$ the $\ell$th Veronese is generated in degree one
and $|\ell K_W|$ has positive dimension. We principalize the base
ideal by smooth blowups
\cite[Theorem~1.0.1]{Wlo}. On the resulting variety, still denoted
by $W$, we have
\[
                  \ell K_W\sim M+\sum_i f_iF_i
\]
with $M$ base point free and numerically nonzero, and the $F_i$
smooth prime divisors. Indeed pullback identifies pluricanonical
sections by extension across codimension two. The relative canonical
divisor contributes to the fixed part. Since products span the sections
of all multiples and the moving system is free, the fixed multiplicity
of $F_i$ in $|k\ell K_W|$ is exactly $kf_i$ for every $k\geq1$.

If $M$ were in the rational numerical span of the $F_i$, we
could increase the moving part at the expense of a fixed
multiplicity. For linear equivalence this would immediately
contradict the equality just proved. With numerical equivalence
we must also dispose of a twist in $\Pic^0(W)$.

We assume for a contradiction that $M\equiv\sum c_iF_i$. Intersecting with an ample
$(m-1)$st power shows that some $c_i>0$. For small positive rational
$\delta$ we have another numerical expression
\[
          \ell K_W\equiv (1+\delta)M+\sum_j(f_j-\delta c_j)F_j
\]
with all coefficients nonnegative and a smaller coefficient at $F_i$.
After clearing denominators and killing N\'eron--Severi torsion, a
general member of the free part gives a section of
$\OO_W(bK_W)\otimes Q$, $Q\in\Pic^0(W)$, with multiplicity less than
$r_i=(b/\ell)f_i$ at $F_i$. Here $b$ is divisible by $\ell$.

It suffices to find a torsion twist for which the same drop in
multiplicity occurs, since we can then take a power of the
section. To do so we vary $Q$ while keeping at least
\[
                    j=h^0(W,\OO_W(bK_W)\otimes Q)
\]
sections. Shibata's theorem
\cite[Theorems~1.3 and 3.9]{Shi}, applied to the Albanese morphism,
the pair $(W,0)$ and $bK_W$, puts $Q$ on a torsion translate of an
abelian subvariety contained in
\[
          \{Q'\in\Pic^0(W):h^0(W,\OO_W(bK_W)\otimes Q')\geq j\}.
\]
Here pullback identifies the Picard varieties of the Albanese and
of $W$. At $Q$ we have
\[
              h^0(W,\OO_W(bK_W-r_iF_i)\otimes Q)<j .
\]
By semicontinuity the strict inequality persists on an open
neighborhood of $Q$ in the translate. This is why we took the
actual value of $h^0$ at $Q$ for the threshold $j$. At most $j-1$
independent sections there vanish to order $r_i$ along $F_i$,
while at least $j$ sections are available. Torsion points are
dense in the translate. Choosing one in this open set and raising
a section of insufficient multiplicity to the order of the twist
contradicts the fixed multiplicity on an untwisted multiple.

When $\kappa(W)=0$ we need only a divisor class outside the
span of the fixed components. After resolving the zero divisor of a
nonzero canonical form, we may write $K_W\sim\sum f_iF_i$ with $M=0$,
where the sum may be empty. An ample divisor $H$ cannot belong to the rational
numerical span of the $F_i$. Otherwise $K_W-\delta H$ would be
numerically equivalent to an effective rational divisor for some
$\delta>0$, making $K_W$ big. Indeed after clearing denominators
the numerically trivial twist of the ample part is still ample.

By numerical duality we can now take a rational linear combination
$C$ of curves annihilating the $F_i$ and pairing nontrivially with
$M$ in the first case or $H$ in the second. In the first case
$\ell K_W\cdot C=M\cdot C\ne0$.

The resulting class $C$ in $H^{2m-2}(W,\Q)$ is nonzero and of type
$(m-1,m-1)$. To test $x\star_\tau C$ for $x$ even, it suffices to
pair with even classes. A primary unit kills any positive-degree
primary invariant here, and all remaining positive-degree terms
vanish by Lemma~\ref{marked}.
\end{proof}

In particular $UC=E\smile C$. Only the unit and divisor terms of
$E$ contribute, giving precisely the identity used in the proof
of Theorem~\ref{criterion},
\[
                   UC=aC-(K_W\cdot C)[\mathrm{pt}].
\]

\section{A vanishing theorem for curve insertions}\label{vanishing}

We prove Lemma~\ref{marked} by showing that a nonzero invariant of
the kind in its statement would give another of strictly smaller
positive degree. We measure degree with respect to a fixed very ample
divisor $H$ on $W$ and work with curve classes modulo algebraic
equivalence, as in \cite[\S3.1]{AF}. In bounded $H$-degree there
are only finitely many such effective classes, by the connected
components of the Chow varieties. Vanishing for each class implies
the assertion for numerical degrees by summing over the open and
closed parts of the stable-map spaces.

If the lemma fails, we choose a nonzero invariant of least
positive $H$-degree $b$ among all those in its statement, allowing
descendants. We write $\beta$ for its class and $k$ for the number
of markings. The dimension constraint gives
\[
 m-3-K_W\cdot\beta+k\geq m-1+(k-1),\qquad K_W\cdot\beta\leq-1 .
\]
By \eqref{decomp} and the hypothesis on $\alpha$ we can therefore
choose a divisor $D=F_i$ with
\[
                    D\cdot\beta<0,\qquad \alpha|_D=0.
\]
These two conditions have complementary effects in the degeneration
to the normal cone of $D$. The vanishing of the restriction keeps
the distinguished mark on the $W$ side. The negative intersection
prevents the piece carrying it from retaining the whole class
$\beta$, since its intersection with $D$ is a sum of contact orders.
This gives the desired drop in degree, at the cost of introducing
relative conditions.

To contradict minimality we must turn these conditions back into
ordinary descendants without losing the distinguished insertion.
For this we degenerate a second time to the normal cone of the
\emph{same} divisor, using the triangular argument of Maulik and
Pandharipande \cite[\S\S2.3--2.4, Lemma~4]{MP}.

\subsection{Degeneration to the normal cone}
We write $j:D\hookrightarrow W$ for the inclusion, $N=N_{D/W}$
for the normal bundle and $\pi:P=\PP_D(\OO_D\oplus N)\to D$ for
the bundle projection. Blowing up $W\times\PP^1$ along $D\times\{0\}$
gives a projective flat family with smooth total space and central
fiber $W\cup_D P$, a transverse union with first-order smoothing.
We denote the joining section of $P$ by $S_\infty$ and the opposite
section by $S_0$.
The projection to $W$ restricts to the identity on the first component
and to $j\pi$ on the second.

We use the scheme case of the degeneration formula of Abramovich
and Fantechi \cite[Theorems~4.11 and 5.9]{AF}. Since specialization
in this formula fixes the class in the total space, we first
explain how to recover the class on the smooth fiber and how to
recognize a proposed splitting.

The inclusion of a smooth fiber is split on curve classes by the
proper projection to $W$. If $e$ and $j_0$ denote the inclusions
of a smooth fiber and the central $W$, respectively, and $F$ is a
fiber of $P\to D$, then
\begin{equation}\label{totalclass}
                e_*\gamma=(j_0)_*\gamma+(D\cdot\gamma)[F] .
\end{equation}
Indeed after blowdown $e_*\gamma$ and $(j_0)_*\gamma$ have the same
image. By the Chow blowup formula
\cite[Proposition~6.7(e) and Example~8.3.9]{Fulton}, their difference
comes from a zero-cycle on $D$ by taking exceptional fibers.
These fibers are algebraically equivalent since $D$ is connected,
and intersection with $P$ gives the coefficient, as $P\cdot F=-1$.
Thus the specialization formula singles out the desired smooth-fiber
class, and projected classes in a splitting sum to it. On smooth
fibers there are no expansions or root constructions, and the
obstruction theory of \cite[Appendix~C]{AF} relative to prestable
curves is the usual stable-map theory.

We use numbered relative markings (roots) with primary weights.
For $l$ roots of contact orders $q_1,\ldots,q_l$ the gluing
coefficient is $\prod q_i/l!$, with contraction against the
cohomology diagonal of $D$ and the graded permutation signs
\cite[Definitions~4.4--4.5, Theorem~5.9 and Remark~5.10]{AF}.
The gluing pushforward gives a single factor $q_i$ per root
\cite[Proposition~5.18 and Corollary~5.19]{AF}. An individual
relative invariant with specified roots carries no partition
denominator.

The ordinary descendants $\tau_a(\xi)$ use
$\ev^*\xi\,\psi^a$ with the cotangent at the section of the coarse
source of the stable map. The contraction to the unexpanded target
with stabilization is an isomorphism near these sections, and gluing
at relative markings does not change the ordinary cotangents
\cite[Definition~4.1, \S\S4.3 and 5.10]{AF}. In particular a
vertical component on an intermediate level meeting both ends
and carrying an ordinary mark has at least three special points.

\subsection{Separating the connected components}
The graph of connected pieces in a connected genus-zero splitting
is a tree. We need to extract a nonzero connected relative invariant
at the vertex carrying $\alpha$. This requires a product formula
for the vertices on each side, since their maps may initially use
a common expansion.

To separate their virtual classes we use the pushforward of
\cite[Proposition~4.14 and Corollary~4.15]{AF}. If there is an edge,
each vertex has a root, as required in \cite[\S4.7.1]{AF}, even for
a piece without ordinary marks. With no edges there is just one
vertex and no separation is necessary.

For the corrected pushforward hypotheses we use Herr and Wise
\cite[arXiv version, \S4.9 and Lemma~4.1]{HW}. We use the same
auxiliary rooting order at every node of the common and separated
expansions. A uniform choice is possible because the
bound $b$ on projected degree bounds the contact orders on every
level of an expansion.

We choose an integer $c$ with $cH\pm D$ ample. For projected
$H$-degree at most $b$, the total contact at any cut starting from
the $W$ side is $D\cdot z$, where $z$ is the class projected from
the part up to that cut. At the first cut this is the relative
contact equation. On each intermediate bundle the class of the
outgoing section minus the incoming one is the pullback of $c_1(N)$,
giving the assertion successively. Hence the total is at most $cb$.
The same bound works on expansions of $(W,D)$. On a separated
$P$ side one starts with prescribed contacts of sum at most $cb$
and the total variation across the intervening levels is at most
$cb$ by the same calculation in reverse. These estimates apply
to the sum over the separated pieces, since both the prescribed
contacts and the projected degrees add. Thus one common multiple
of the positive integers up to $2cb$ suffices in both degenerations.
Every level of the common refinement survives in at least one
separated expansion, and the fiber covers inserted on other pieces
have equal contact at both ends. We extend this choice to the
remaining profiles by divisibility. With common orders the refinement is
the proper logarithmic blowup of \cite[\S4.9]{HW}. That section
also checks the pushforwards for the degeneration formula and
independence of twisting. We shall use the latter
\cite[Theorem~4.7]{AF} for a separated numerical integral.

\subsection{The first degeneration and the drop in degree}
In the degeneration of the absolute invariant of least positive
degree $b$, we lift all ordinary classes by projection to $W$. The lift of
$\alpha$ restricts to $\pi^*j^*\alpha=0$ on $P$, so the distinguished
mark in any nonzero term lies on the $W$ side. Its connected piece has
positive degree. A degree-zero piece would have contact sum zero
and no edges, making it the whole tree. On the other hand, if it
had degree $b$, every other projected class would be zero by
ampleness. Its class would be $\beta$, contradicting the nonnegative
sum of its contacts. Expanding the gluing diagonals in dual bases,
we obtain a nonzero connected relative invariant of $(W,D)$ of
degree strictly between zero and $b$, with the distinguished mark,
some of the other ordinary marks and primary relative weights.

\subsection{The second degeneration}
The relative invariant we have found need not be the only term
when we try to recover it by degenerating an absolute invariant.
We are free, however, to use \emph{any} nonzero relative invariant
in this smaller range. We choose one for which all competing
terms can be excluded.

Among the nonzero connected genus-zero relative invariants of
$(W,D)$ of positive degree below $b$ with the ordinary insertions
allowed in Lemma~\ref{marked}, we choose one of least degree and,
subject to this, with the fewest ordinary marks. These choices
will keep the entire projected class and all the old marks on a
single vertex. To control the relative conditions at this vertex
we next maximize the number of roots.

There is still an ambiguity. Two contacts $(2,1_D)$ could be
replaced by $(3,1_D)$ and $(1,1_D)$ without changing either
the total contact or the number of roots. We must prevent two
nontrivial conditions from combining in this way. We write
$(\mu_i,\delta_i)$ for the orders and weights of the roots, using
a fixed homogeneous basis of $H^*(D)$ containing $1_D$. Subject
to all the preceding choices, we maximize
\begin{equation}\label{maximal}
       \sum_i\left(\mu_i-1+\frac{\deg\delta_i}{2}\right)^2 .
\end{equation}
The quantity being squared is zero precisely for $(1,1_D)$.
We shall see that it is additive when conditions combine, so
that its square detects any such combination. The degrees are
cohomological and may be odd. All these extrema exist since the
total contact is bounded and there are finitely many weight degrees.

Let $\gamma$ be the class of the chosen invariant and $l$ its
number of roots. We form an absolute invariant by retaining the
ordinary insertions in their original order, omitting the $t$ parts
$(1,1_D)$ and replacing each remaining part, indexed by $i\in S$,
by the labelled descendant
\begin{equation}\label{added}
                  \tau_{\mu_i-1}(j_*\delta_i).
\end{equation}
The increase in the complex virtual dimension is $D\cdot\gamma-t$,
exactly the sum of the $\mu_i$ for $i\in S$. Each insertion
\eqref{added} has cohomological degree $2\mu_i+\deg\delta_i$,
and the class $j_*\delta_i$, if nonzero, has degree at least two.
The resulting absolute invariant of class $\gamma$ therefore
vanishes by minimality of $b$.

We again degenerate to the normal cone of $D$. Projection to $W$
lifts the original insertions as before, keeping the distinguished
mark on $W$. For the new insertions \eqref{added} we use Gysin
pushforward from the strict transform of $D\times\PP^1$. This copy
of $D\times\PP^1$ misses the central $W$ and meets $P$ transversely
along $S_0$, so the new marks all lie on $P$ with classes
$[S_0]\pi^*\delta_i$. The lift works even when $j_*\delta_i$ vanishes
on the smooth fiber.

For any labelled graph whose contribution after contraction of
its diagonals is nonzero, we may apply the two minima to a single
nonzero term in the expansion of these diagonals,
using the fixed basis on the $W$ side and its dual on the $P$ side.
The $W$ vertex carrying $\alpha$ again has positive degree. Its
relative invariant is nonzero, so by minimality it has the entire
degree of $\gamma$. All other pieces have projected degree zero,
so no other $W$ vertex can have an edge. There is exactly one $W$
vertex, in class $\gamma$. By the second minimum, all the original
marks lie on this vertex. These conclusions concern
the graph itself. Each connected piece on $P$ is vertical
and joins $W$ just once, as two edges between the same vertices
would give a cycle. Its fiber degree equals the contact order $q$
at that root. We call such a piece a cap.

\subsection{The distribution of the added marks}
It remains to show that each added mark lies on a cap of its own.
We now restore the sum over all basis terms for the fixed graph.
For a cap with added marks $J\subseteq S$ and contact order $q$,
we denote evaluation at the relative marking by $\ev_{\mathrm{rel}}$,
with values in $D$. All ordinary evaluations have the
same projection to $D$ because the source is connected and vertical.
The virtual dimension is
\[
             m-3+2q+1+|J|-q=\dim D+q+|J|-1 .
\]
By the projection formula we can first set aside the classes
$\delta_i$, keeping them in the order of the labels. We integrate
\[
       \prod_{i\in J}\bigl(\ev_i^*[S_0]\,\psi_i^{\mu_i-1}\bigr)
\]
against the virtual class of the cap and push forward by
$\ev_{\mathrm{rel}}$.
Homology in degrees above $2\dim D$ vanishes. Thus a nonzero
pushforward requires
\begin{equation}\label{capbound}
                    \sum_{i\in J}\mu_i\geq q+|J|-1 .
\end{equation}
In case of equality the pushforward is a scalar times $[D]$.
Contraction with the full diagonal therefore gives $W$ the same
scalar times the ordered cup product $\prod_{i\in J}\delta_i$,
with the empty product equal to $1_D$. This holds also for odd
and nonalgebraic weights, with the Koszul sign for regrouping the
labels understood. It need not hold for a single basis term.

We write $l'$ for the new number of roots. Since $\sum q=D\cdot\gamma
=\sum\mu_i$, summing \eqref{capbound} gives
\[
                 D\cdot\gamma-t\geq D\cdot\gamma+|S|-l',
\]
or $l'\geq l$. The basis term chosen above already gives a nonzero
relative invariant with $l'$ roots at the $W$ vertex, so maximality
gives $l'=l$ and equality on every cap.

We now expand the cup products in the fixed homogeneous basis.
Since the graph contributes, some term gives a nonzero
relative invariant of $(W,D)$. Every basis weight $\delta$ occurring
in the product for $J$ has degree $\sum_{i\in J}\deg\delta_i$, so
\[
       q-1+\frac{\deg\delta}{2}
         =\sum_{i\in J}\left(\mu_i-1+\frac{\deg\delta_i}{2}\right).
\]
All summands on the right are strictly positive, since we omitted
the parts $(1,1_D)$. Grouping any two would strictly increase
\eqref{maximal} for this nonzero invariant, contradicting the
last maximality condition.

Consequently each added mark occupies a separate cap with its
original order. The remaining $t$ caps have order one and carry no
ordinary markings. If $l=0$, the unique term is the chosen relative
invariant itself. By \eqref{totalclass} the indicated splitting has
the required class in the total space.

\subsection{The coefficient of a single contact}
We have isolated the chosen relative invariant. It remains to
check that its coefficient is nonzero. The essential factor is
the scalar for a cap of contact order $q$ with one insertion
$\tau_{q-1}([S_0])$. Its value is $1/q!$, as in the genus-zero
calculation of Okounkov and Pandharipande \cite[Lemma~1.4]{OP}.
The idea is to impose contact $q$ at $S_0$ as well. This isolates
the degree $q$ cover of a fiber totally ramified at both ends.
We give the jet argument on the expanded relative space used here
to specify both the cotangent and the stack multiplicity.

We write $x$ for the ordinary mark and $y$ for the relative one.
To compute the scalar, we pair the pushforward with the point
class of $D$. By independence of twisting we may take the auxiliary
root order at the outer profile $\{q\}$ to be $q$. The transverse
lift in \cite[Lemma~1.4 and \S4.3]{AF} then has ordinary source
marking at $y$. On the unexpanded locus the divisor pullback is
$qy$, and its root with section is $\OO(y)$ with the section cutting
out $y$. It is unique up to unique isomorphism preserving the
section. In particular no trivialization of a marked gerbe is to
be counted.

We denote the coarse universal curve by $p$ and its map to the
unexpanded $P$ by $f$. The defining section of $S_0$ induces a section
of the rank $q$ bundle
\[
           p_*\bigl(f^*\OO_P(S_0)|_{qx}\bigr).
\]
Its zero scheme imposes contact at least $q$ at $x$. The jet
filtration gives top Chern class
\[
               \prod_{j=0}^{q-1}\bigl(\ev_x^*[S_0]+j\psi_x\bigr).
\]
On the total space $(\ev_x^*[S_0])^2$ need not vanish. It equals
$\ev_x^*[S_0]\,\ev_{\mathrm{rel}}^*c_1(N_{S_0/P})$. In a term
with $a\geq2$ factors of $\ev_x^*[S_0]$, pulling
out the $a-1$ base factors leaves dimension $\dim D+a-1$ before
pushforward to $D$. Such terms therefore contribute zero. After
pushforward only $(q-1)!\,\ev_x^*[S_0]\psi_x^{q-1}$ remains.

We check that the zero scheme lies entirely in the unexpanded
locus. We orient the contact edges of the source tree toward the
outer relative mark and adjoin an end vertex there. Every component
of positive fiber degree on its own level has an outward contact.
Following such a contact to the next level gives another positive
component or the end. Thus every positive component is connected
to the unique end by these edges, and each has just one outgoing
edge by the tree property. There can be no further edge between
positive components. A maximal contracted subtree would have only
one attachment to the positive components and at most one mark.
For $v$ contracted vertices this gives at most $2(v-1)+2<3v$
special points counted on the components, contrary to stability.

At a zero of the section, $x$ maps to $S_0$, so its component lies
on the main level. It has degree at least $q$, exhausting the main
degree. There is only one outgoing edge, and every positive component
of the next level must have an incoming contact. Inductively there
can be only a chain beyond the main component. Each intervening
level would consist of a cover fully ramified at both ends with no
ordinary mark. Simultaneous scalings of source and target give
continuous automorphisms, also after finite rooting. Such a level
is unstable.

In a local trivialization of the bundle over $D$ we choose a
coordinate on the source with $x=0$ and $y=\infty$. The map is
then a polynomial, which we can make monic by rescaling the
coordinate. The chart consists of the polynomials
\[
                         z^q+\sum_{j=0}^{q-1}a_jz^j
\]
modulo the residual group $\boldsymbol\mu_q$ of scalings.
The chart is smooth of the expected relative dimension $q$ over
$D$. Equivalently, the pullback of the fiberwise logarithmic tangent
bundle is $\OO_{\PP^1}(q)$, unchanged by the target root in logarithmic
coordinates, and the base directions are trivial. Their first
cohomologies vanish. Allowing the transverse preimage to move adds
only a quotient supported at the mark to the map deformation sheaf
\cite[Appendix~C]{AF}. The jet equations are transverse in the
$q$ polynomial coefficients. Thus the localized top Chern class
on the virtual cycle is supported in this unobstructed open set,
and pushes forward to $[D]/q$. Division by $(q-1)!$ gives the
claimed scalar. With no ordinary marking and $q=1$ the same tree
argument leaves one isomorphism per fiber, unobstructed and without
stabilizer. Its scalar is one.

\subsection{Conclusion of the degeneration}
We place the original ordinary markings first. Each injection of the $l-t$
labelled new marks into the $l$ numbered roots gives the same
contribution. Contraction with the diagonal of $D$ recovers each
relative weight.
Exchanging two assignments produces the graded permutation sign
both in regrouping their weights and in reordering the roots of
the relative invariant. These signs cancel. Caps without ordinary
markings carry the even weight $1_D$, and identical odd parts of
the same order would already force the chosen relative invariant
to vanish by antisymmetry.
Hence the absolute invariant of class $\gamma$ is the chosen
relative invariant multiplied by
\[
          \frac{l!/t!}{l!}
             \prod_{i\in S}\frac{\mu_i}{\mu_i!}
                   =\frac{1}{t!\prod_{i\in S}(\mu_i-1)!}.
\]
It is therefore nonzero. Since $0<H\cdot\gamma<b$, this contradicts
the minimality of $b$. This proves Lemma~\ref{marked} and completes
the construction of the curve class used in Theorem~\ref{criterion}.\qed

\end{document}